\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,left=1.15in,right=1.15in,top=1.05in,bottom=1.08in,
            headheight=15pt,headsep=19pt,footskip=29pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,47,69}
\definecolor{accent}{RGB}{0,95,100}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
            pdfauthor={Sayed Barez},
            pdftitle={The global converse theorem for GLn with twists through half the rank},
            pdfsubject={Automorphic representations and Rankin-Selberg L-functions},
            pdfkeywords={global converse theorem, GLn, cuspidal automorphy, Whittaker models}]{hyperref}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\sffamily\color{ink}%
    Sayed Barez\hfil The global converse theorem for $\mathrm{GL}_n$}%
    \vskip 4pt\hbox{\color{accent}\rule{\textwidth}{.4pt}}}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil{\small\sffamily\color{ink}\thepage}\hfil}%
  \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{thm}[lemma]{Theorem}
\theoremstyle{remark}
\newtheorem{example}[lemma]{Example}
\newcommand{\A}{\mathbb A}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\av}{\mathcal P}
\newcommand{\JJ}{\mathcal J}

\newcommand{\dual}[1]{\widetilde{#1}}

\newcommand{\dd}{\,d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries The global converse theorem for $\mathrm{GL}_n$\\[4pt]
with twists through half the rank\par}
\vspace{12pt}
{\large Sayed Barez\par}
\vspace{4pt}
{\small December 16, 2026\par}
\end{center}
\begin{abstract}
Let $F$ be a global field and let $\pi$ be an irreducible generic representation of $\mathrm{GL}_n(\mathbb A_F)$ with automorphic central character and the usual polynomial bounds on its unramified Satake parameters. We prove that $\pi$ is cuspidal automorphic if the completed Rankin--Selberg twists by all cuspidal representations of $\mathrm{GL}_j(\mathbb A_F)$ are entire, bounded in vertical strips and satisfy the standard functional equations for $1\le j\le\lfloor n/2\rfloor$. This proves the global converse conjecture in the formulation of Jacquet and Liu. We attach a chain of linear maps to a character of a block unipotent radical. Removing the first row and last column preserves a vanishing condition on the composite. For a flag with two-dimensional steps, the last block has dimension three or four. It supplies a common hyperplane for comparing any two lines in the first block. Fourier inversion then removes the flag.
\end{abstract}

\section{Introduction}\label{sec:intro}

How far up the sequence of groups $\GL_1,\GL_2,\ldots$ must one twist to
recognize a cuspidal representation of $\GL_n$? The converse theorem of
Cogdell and Piatetski-Shapiro \cite{CPS94,CPS99} reaches rank $n-2$
for $n\ge 3$. Jacquet's global converse conjecture asks for
$\lfloor n/2\rfloor$ \cite[\S8, Conjecture~1]{CPS99}.
We prove the conjecture in the generic setting of
Jacquet and Liu \cite[pp.~2--4]{JL}. See also
Yan and Zhang \cite[Conjecture~1.3]{YZ}.

Let $F$ be a number field or a global function field, $\A=\A_F$,
$G_k=\GL_k$, and $\psi$ a nontrivial character of $F\backslash\A$.
Let $\pi=\bigotimes'_v\pi_v$ be an irreducible admissible generic
representation of $G_n(\A)$. At the archimedean places we take the
smooth moderate-growth globalizations with continuous Whittaker
functionals. Outside a finite set of places the factors are spherical,
and we assume, for one $M\ge0$, that their Satake parameters satisfy
\begin{equation}\label{eq:satake}
 q_v^{-M}\le |\alpha_{v,i}|\le q_v^M\qquad(1\le i\le n).
\end{equation}
Here $q_v$ is the residue field cardinality. We use completed
$L$-functions with all local factors.

\begin{mainthm}[Global converse theorem]\label{thm:main}
Let $n\ge2$, and suppose that the central character of $\pi$ is
trivial on $F^\times$. For every $1\le j\le\lfloor n/2\rfloor$
and every irreducible cuspidal automorphic representation $\tau$ of
$G_j(\A)$, suppose that $L(s,\pi\times\tau)$ extends to an entire
function, is bounded in vertical strips and satisfies
\begin{equation}\label{eq:fe}
 L(s,\pi\times\tau)
 =\varepsilon(s,\pi\times\tau,\psi)\,
    L(1-s,\dual\pi\times\dual\tau).
\end{equation}
Then $\pi$ is cuspidal automorphic.
\end{mainthm}

The tildes denote contragredients and the epsilon factor is the
standard product of local epsilon factors. The twist family includes
ramified representations. The hypothesis in rank one runs over
idele class characters. As in \cite[\S2]{JL}, the products converge
in a right half-plane. Indeed \eqref{eq:satake} bounds the
unramified parameters of both $\pi$ and $\dual\pi$, and the
usual bounds for the fixed automorphic twist give convergence
by the argument of \cite[Lemmas 2.2--2.3]{CPS94}.

The ranks $2,3,4$ are classical
\cite{JLang,JPSS,CPS4}. We treat $n\ge5$. The proof starts
from the projection identity of Cogdell and Piatetski-Shapiro as
stated in \cite[Theorem 2.2]{JL}. It gives a family of vanishing
Fourier coefficients of a difference $f=U-V$ of two Whittaker sums.
The function $U$ is attached to a rational hyperplane, and $V$
to a rational line in it. The goal is to show that $U=V$.

\subsection*{How the rank enters}
A character of the upper radical of a decomposition into $s+1$ blocks
is described by a chain
\[
 A_0\xrightarrow{T_0} A_1\xrightarrow{T_1}\cdots
       \xrightarrow{T_{s-1}} A_s.
\]
Choose a first vector $e\in A_0$ and a last covector $h\in A_s^*$.
We show that the associated coefficient of $U_{\ker h}-V_{Fe}$
vanishes whenever
\begin{equation}\label{eq:scalarintro}
                 hT_{s-1}\cdots T_0 e=0,
\end{equation}
using twists only through rank $n-s-2$. The proof removes the
two endpoints. It preserves the scalar in \eqref{eq:scalarintro}
while lowering the ambient dimension and the number of arrows
by two each.

Take $r=\lfloor n/2\rfloor$ and $s=n-r-2$. Give each of the first
$s$ blocks dimension two. Then
\[
 \dim A_s=n-2s=
 \begin{cases}3 &\text{if $n$ is odd},\\
               4 &\text{if $n$ is even}.\end{cases}
\]
For each character, a nonzero $h$ kills the image of its last arrow.
This one covector works for every line in $A_0$. Subtraction eliminates
$U_{\ker h}$. The resulting equalities initially see only the
characters of the abelianization of the radical. To recover the
functions themselves, we vary the flag separately for each Fourier
frequency. The last part of the proof shows why blocks of dimension
two suffice for this inversion.

\section{Whittaker sums and the analytic input}\label{sec:analytic}

Write $N_k$ for the standard upper unitriangular group of $G_k$ and put
\[
 \psi_k(u)=\psi\left(\sum_{i=1}^{k-1}u_{i,i+1}\right).
\]
For a split unipotent group $D$ appearing below, write
$[D]=D(F)\backslash D(\A)$ with invariant measure of mass one.
For a character $\chi$ of $D(\A)$ trivial on $D(F)$ set
\begin{equation}\label{eq:coeff}
 \av_{D,\chi}f(g)=\int_{[D]}f(ug)\chi(u)^{-1}\dd u .
\end{equation}
Here $f$ is continuous and left $D(F)$-invariant. We write
$\av_D$ for the trivial character. Vanishing of a coefficient
will always mean vanishing at \emph{every} right argument $g$.

Take a vector $\xi$ in the span of smooth pure tensors with the
distinguished spherical vector almost everywhere. This space is
stable under right translation and contains the pure tensors of
$K$-finite vectors. Write $W_\xi$ for its Whittaker function with
character $\psi_n$. Use standard column vectors $e_i$ and their duals
$e_i^*$. Put
\[
 P=\{g:e_n^*g=e_n^*\},\qquad Q=\{g:ge_1=e_1\},
 \qquad
 \begin{aligned}
 U_\xi(g)&=\sum_{\gamma\in N_n(F)\backslash P(F)} W_\xi(\gamma g),\\
 V_\xi(g)&=\sum_{\gamma\in N_n(F)\backslash Q(F)} W_\xi(\gamma g).
 \end{aligned}
\]
We usually suppress $\xi$. Put $H_0=\ker e_n^*$ and $L_0=Fe_1$.
Left translation by the rational center acts trivially. Consequently
$U$ is left invariant under the rational stabilizer of $H_0$ and
$V$ under that of $L_0$.

\begin{lemma}\label{lem:basic}
The sums $U,V$ are continuous. Each has zero constant term along
the radical of every standard maximal parabolic. Their coefficients
along $N_n$ agree for every nondegenerate character.
\end{lemma}
\begin{proof}
Absolute convergence locally uniformly in $g$ and the assertion on
constant terms for $U$ are \cite[Lemma 6.1]{CPS94}.
For the second sum use the automorphism
\[
 \iota_k(g)=w_k\,{}^t g^{-1}w_k ,
\]
where $w_k$ reverses the basis. It exchanges $P$ and $Q$ in rank
$n$, reverses the standard maximal cuts and takes $\psi_n$ to
$\psi_n^{-1}$. The Whittaker function composed with $\iota_n$ is
in the corresponding dual model with inverse character.

For clarity, $\av_{N_n,\psi_n}U(g)=W_\xi(g)$. Use representatives
$\diag(\gamma,1)$ for $\gamma\in N_{n-1}(F)\backslash G_{n-1}(F)$.
Integration in the last column above the diagonal against its last
coordinate selects precisely $e_{n-1}^*\gamma=e_{n-1}^*$ by
additive orthogonality. The remaining cosets are those of the
last-row mirabolic in rank $n-1$ modulo $N_{n-1}(F)$.
Iterating selects the identity coset. The same calculation after
$\iota_n$ gives $W_\xi(g)$ for $V$. Local uniform absolute
convergence justifies the integrations. Rational diagonal conjugation
carries the standard character to any nondegenerate one and preserves
both left invariances needed for the comparison.
\end{proof}

For $1\le j\le k-2$ let $Y_{k,j}$ be the upper unipotent radical
with block sizes $(j+1,1,\ldots,1)$, and put $i=j+2$. Define
$\JJ(k,j)$ for a function $f$ by the requirement
\begin{equation}\label{eq:J}
 \av_{Y_{k,j},\chi} f=0,\qquad
 \chi(y)=\psi\left(c_1 y_{1i}+
                  \sum_{a=i}^{k-1} c_a y_{a,a+1}\right)
\end{equation}
for all choices of the displayed coefficients in $F^\times$.
Empty sums are zero.

\begin{prop}[Projection identity]\label{prop:projection}
Under the hypotheses of Theorem~\ref{thm:main}, $f=U-V$
satisfies $\JJ(n,j)$ for $1\le j\le r$ when $n\ge5$.
\end{prop}
\begin{proof}
Let $\alpha_j$ send $e_{j+1}$ to $e_1$, send $e_a$ to $e_{a+1}$
for $1\le a\le j$, and fix the remaining vectors.
The conditions $A(n,0),\ldots,A(n,j)$ of \cite[\S2]{JL} hold
by the central character assumption and \eqref{eq:fe} with the
analytic hypotheses in every rank through $j$. The projection
identity \cite[Theorem 2.2]{JL}, due to Cogdell and Piatetski-Shapiro
\cite{CPS99,Cog}, gives
\[
 \av_{Y_{n,j},\psi_n}U(g)
   =\av_{Y_{n,j},\psi_n}\bigl(V(\alpha_j\,\cdot\,)\bigr)(g).
\]
Here $\psi_n$ denotes its restriction. Replace $g$ by
$\alpha_j^{-1}g$ and change variables to $\alpha_j y\alpha_j^{-1}$.
The group is unchanged. Since $\alpha_j\in P(F)$, the difference
of the two integrands now involves $f$. The edge $(j+1,j+2)$
has moved to $(1,j+2)$ and the later edges are unchanged. Rational
diagonal conjugation assigns arbitrary nonzero weights to these
edges since they form a path.
\end{proof}

The remainder of the argument uses only the rational invariances,
Lemma~\ref{lem:basic} and the identities \eqref{eq:J}. In particular
we use the projection identity directly, without the subsequent
unipotent reductions of \cite{JL}.

\section{Fourier descent by two ranks}\label{sec:descent}

We first record the Fourier inversion used in the proof. All the
quotients used for inversion are vector groups. In other steps we
will only need integration in stages.

\begin{lemma}[Inversion on a quotient]\label{lem:inversion}
Let $D\triangleleft E$ be split unipotent groups over $F$ with
$E/D$ a vector group. Let $f$ be continuous and left $E(F)$-invariant,
and let $\chi$ be a character of $E(\A)$ trivial on $E(F)$.
If $\av_{E,\chi\lambda}f=0$ for every character $\lambda$ of
$[E/D]$ inflated to $E(\A)$, then $\av_{D,\chi|_D}f=0$.
\end{lemma}
\begin{proof}
Fix $g$. The function of a lift $t\in E(\A)$ given by
\[
     \chi(t)^{-1}\int_{[D]}f(utg)\chi(u)^{-1}\dd u
\]
is independent of the lift by right translation in $[D]$.
Rational conjugation preserves the normalized measure and
$\chi|_D$. Thus the function descends to the compact additive
quotient $[E/D]$. It is continuous and its Fourier coefficients
are the indicated integrals by integration in stages. The characters
of $F\backslash\A$ are $x\mapsto\psi(cx)$ for $c\in F$
\cite[Proposition 7-15]{RV}. Fourier uniqueness and evaluation
at zero prove the assertion.
\end{proof}

For the triangular groups used here the quotient maps admit sections
in block coordinates over $F$ and over $\A$. In particular integration
in stages above uses the normalized measures on the fibers and base.
We also use the following implication for any such normal subgroup,
even when the quotient is nonabelian. If a character of $E$ restricts
to the given character of $D$ and the $D$-coefficient vanishes at
every translate, then its $E$-coefficient vanishes. This follows by
performing the $D$-integration first.

\subsection{The hypotheses in smaller rank}
For $k\ge2$, let $f$ be a continuous function on $G_k(\A)$
satisfying the following three conditions.
\begin{enumerate}
\item[(i)] It is left invariant under every $\gamma\in G_k(F)$
with $\gamma e_1=e_1$ and $e_k^*\gamma=e_k^*$.
\item[(ii)] Its constant terms along all standard maximal parabolic
radicals vanish.
\item[(iii)] Its coefficients along $N_k$ for every nondegenerate
character vanish.
\end{enumerate}
By (i) we may use any rational basis adapted to the two endpoints,
meaning that the first vector is $e_1$ and the last dual covector
is $e_k^*$. Indeed the corresponding basis change preserves $f$
on the left and can be absorbed in the right argument. This
principle applies to (ii), (iii) and each identity $\JJ(k,j)$.

For $k\ge3$ let $M$ be the middle space of dimension $k-2$. Write
\[
 R=\left\{r(x,y,z)=
 \begin{pmatrix}
 1&x&z\\0&I_M&y\\0&0&1
 \end{pmatrix}\right\},\qquad Z=\{r(0,0,z)\}.
\]
Here $x$ is a row on $M$ and $y$ a column in $M$. The group $R/Z$
is additive. For $a\in M$ and $b\in M^*$ over $F$, put
\begin{equation}\label{eq:C}
 C_{a,b}(g)=\int_{[R]}f(r(x,y,z)g)\psi(-xa-by)\dd r.
\end{equation}
If $a=0$ integrate the first row first, and if $b=0$ integrate
the last column first. In both cases (ii) gives $C_{a,b}=0$.

\begin{lemma}[Exchange of a column and a row]\label{lem:exchange}
Assume $\JJ(k,j)$. Put $i=j+2$, $B=\langle e_2,\ldots,e_{j+1}\rangle$
and let $Y_0\subset Y_{k,j}$ be the kernel of the column
$y\mapsto y_{B,i}$. The coefficient of $f$ along $Y_0$ with the
restriction of \eqref{eq:J} vanishes. It still vanishes if we
adjoin the row from $B$ to $F e_1$ with any character on that row.
\end{lemma}
\begin{proof}
For a rational row $w$ on $B$, extended by zero on the other
coordinates, the matrix $u_w=I+e_1 w$ belongs to the stabilizer
in (i) and normalizes $Y_{k,j}$. We have
\[
 (u_w y u_w^{-1})_{1i}= y_{1i}+w y_{B,i},\qquad
 (u_w y u_w^{-1})_{a,a+1}=y_{a,a+1}\quad(a\ge i).
\]
The column $y_{B,i}$ is additive because the first $j+1$ positions
form one identity block. Conjugating \eqref{eq:J} therefore supplies
all column frequencies $c_1w$, as $c_1\ne0$. Apply
Lemma~\ref{lem:inversion}. On $Y_0$ the same calculation shows that
the row group normalizes $Y_0$ and fixes the restricted character.
Integrate the zero coefficient at row translates against the desired
row character.
\end{proof}

\begin{lemma}[Outer coefficients]\label{lem:outer}
The identity $\JJ(k,k-2)$ kills every nontrivial coefficient on $Z$.
For $k\ge4$, $\JJ(k,k-3)$ gives $C_{a,b}=0$ whenever $ba\ne0$.
\end{lemma}
\begin{proof}
For $j=k-2$ the kernel $Y_0$ in Lemma~\ref{lem:exchange} is $Z$.
For $j=k-3$ the enlarged group is $R$. Its character has $b$ a
nonzero multiple of the last middle covector and $a$ with arbitrary
entries except that its last entry is nonzero. If $ba\ne0$, choose
a basis of $\ker b$ and complete it by $a$ to obtain this form.
\end{proof}

\begin{lemma}[Descent]\label{lem:descent}
Suppose $a,b$ are nonzero and $ba=0$. Choose a basis of $M$ with
first vector $a$ and last dual covector $b$. For fixed $g\in G_k(\A)$
the function
\[
 f_g'(t)=C_{a,b}(\diag(1,t,1)g),\qquad t\in\GL(M)(\A),
\]
satisfies (i)--(iii) in rank $k-2$. For $1\le j\le k-4$,
$\JJ(k,j)$ for $f$ implies $\JJ(k-2,j)$ for $f_g'$.
\end{lemma}
\begin{proof}
The assumptions imply $k\ge4$. Conjugation by an inner rational
matrix fixing $a$ and $b$ preserves $R$ and its character, which
proves (i). For a maximal cut after $\ell$ middle coordinates,
combine the inner radical with $R$. The resulting group contains
the ambient maximal radical at the cut after $\ell+1$ coordinates
as a normal subgroup. The edge from the first vector to the first
middle coordinate lies wholly before the cut. The edge from the
last middle coordinate to the last vector lies wholly after it.
The character is therefore trivial on the ambient maximal radical.
Integrating there first gives (ii). Adjoining the entire inner
upper unitriangular group with any nondegenerate character gives
the full ambient upper unitriangular group with a nondegenerate
character. This gives (iii).

To prove the last assertion, apply Lemma~\ref{lem:exchange} with
trivial character on the restored row. Write the middle basis in
the order
\[
             e_i,\ e_2,\ldots,e_{j+1},\ e_{i+1},\ldots,e_{k-1}.
\]
Here we use the freedom to choose the original middle coordinates
so that $e_i=a$ and $e_{k-1}^*|_M=b$.
The bound $i\le k-2$ makes these choices compatible. In this order
the enlarged group is $R\rtimes Y_{k-2,j}$, with the inner group
embedded in the middle block. Indeed the entries from $B$ to the
column $i$ have been set to zero, so $e_i$ and $B$ form the first
inner identity block. All outer row and column entries are present.
The two edges $(1,i)$ and $(k-1,k)$ give precisely $xa$ and $by$
when their weights are one. The remaining character starts with
$(i,i+1)$ and has the independent weights in $\JJ(k-2,j)$.
Integration over $R$ first proves the assertion.
\end{proof}

\begin{prop}[Central average and full vanishing]\label{prop:base}
In rank $k\ge2$ assume (i)--(iii). The identities $\JJ(k,j)$
for $1\le j\le k-3$ imply $\av_Z f=0$. Those for
$1\le j\le k-2$ imply $f=0$. In rank two set $Z=N_2$.
A range with upper limit less than one is empty.
\end{prop}
\begin{proof}
In rank two, (ii) and (iii) account for the trivial and nontrivial
frequencies of $N_2$. Proceed by induction. To prove the first
assertion it suffices to kill all $C_{a,b}$, by
Lemma~\ref{lem:inversion} for $Z\triangleleft R$.
We already treated the cases with $a=0$ or $b=0$.
For $k=3$ all remaining characters are nondegenerate.
For $k\ge4$ use Lemma~\ref{lem:outer} when $ba\ne0$.
When $ba=0$ and both endpoints are nonzero, the second assertion
in rank $k-2$ requires only $j\le k-4$. Lemma~\ref{lem:descent}
supplies these identities, so $f'_g=0$. Take $t=1$.
This proves the first assertion. With $\JJ(k,k-2)$,
Lemma~\ref{lem:outer} also kills every nontrivial coefficient on
$Z$, and one-dimensional Fourier uniqueness gives $f=0$.
\end{proof}

\section{The coefficient of a flag}\label{sec:flag}

Let $F^k=A_0\oplus\cdots\oplus A_s$ be an ordered decomposition
into nonzero spaces. Its upper block radical $N(A_\bullet)$ consists
of matrices with identity diagonal blocks and arbitrary blocks above
the diagonal. Write $n_{ij}:A_j\to A_i$ for the block of $n$ in
position $(i,j)$. Given $F$-linear maps $T_i:A_i\to A_{i+1}$, set
\begin{equation}\label{eq:flagchar}
 \chi_T(n)=\psi\left(\sum_{i=0}^{s-1}\tr(T_i n_{i,i+1})\right).
\end{equation}
The adjacent blocks add under multiplication. Every character of
their additive quotient is of the form \eqref{eq:flagchar}, by
the perfect trace pairing and adelic duality.

\begin{thm}[Flag coefficient]\label{thm:flag}
Suppose $f$ satisfies (i)--(iii) and $\JJ(k,j)$ for
$1\le j\le k-s-2$. Take $e=e_1\in A_0$ and $h=e_k^*$ supported
on $A_s$. Then
\begin{equation}\label{eq:flag}
 hT_{s-1}\cdots T_0 e=0\quad\Longrightarrow\quad
              \av_{N(A_\bullet),\chi_T} f=0 .
\end{equation}
For $s=0$ the composite is the identity and the radical is trivial.
\end{thm}

\begin{proof}
We induct on the number $s$ of arrows, simultaneously in all ranks.
The case $s=0$ is the full vanishing assertion of
Proposition~\ref{prop:base}. For $s=1$ the root
$I+z e h$ belongs to the radical and its character is
$\psi(z hT_0 e)$. When this is trivial, integrate on this root
first and apply the central average assertion of that proposition.

Suppose $s\ge2$. Put $N=N(A_\bullet)$ and $\chi=\chi_T$.
Choose an adapted basis with
\[
 A_0=Fe\oplus B,\qquad A_s=C\oplus Fv,\qquad
 C=A_s\cap\ker h,\quad h(v)=1.
\]
In these coordinates the middle space in \eqref{eq:C} is
$M=B\oplus A_1\oplus\cdots\oplus A_{s-1}\oplus C$.
Use $R,Z$ of Section~\ref{sec:descent} in this basis.

\medskip
\noindent\textit{Extending the two outer frequencies.}
Let $R_0=R\cap N$. It contains $Z$, and $\chi$ is trivial on
$Z$ since its entry has block gap $s\ge2$. In $R_0$ the row $x$
vanishes on $B$ and the column $y$ has zero component in $C$.
These are the only restrictions. The extensions of $\chi|_{R_0}$
to characters of $R$ trivial on $R(F)$ are exactly
$\psi(xa+by)$ with
\begin{equation}\label{eq:extensions}
 a=a_0+T_0e,\qquad b=hT_{s-1}+b_s,\qquad
                   a_0\in B,\quad b_s\in C^* .
\end{equation}
Covectors here are extended by zero on the remaining summands.
For $s=2$ one has $ba=hT_1T_0e=0$. For $s\ge3$ the possible
supports of $a$ and $b$ are disjoint, so again $ba=0$.

\medskip
\noindent\textit{The shorter flag.}
For $s=2$ set $N'=1$. For $s\ge3$ use the upper radical $N'$
in $\GL(M)$ for the following $s-1$ blocks,
\begin{equation}\label{eq:merge}
 B\oplus A_1,\quad A_2,\ldots,A_{s-2},\quad A_{s-1}\oplus C.
\end{equation}
At $s=3$ this is the pair $B\oplus A_1,A_2\oplus C$.
Embed $N'$ in $N$ by fixing $e$ and $v$. It fixes every vector
$a$ and covector $b$ in \eqref{eq:extensions}. Its character
$\chi'=\chi|_{N'}$ is given by the inner arrows
$T_1,\ldots,T_{s-2}$, with the first precomposed by projection
onto $A_1$ and the last followed by inclusion into $A_{s-1}\oplus C$.
When there is just one arrow both operations apply to it. Thus,
writing $T'$ for the composite of these inner arrows, we obtain
\[
                         bT'a=hT_{s-1}\cdots T_0e=0 .
\]

For each extension \eqref{eq:extensions} we claim
\begin{equation}\label{eq:short}
 \int_{[N']} C_{a,b}\bigl(\diag(1,u,1)g\bigr)\chi'(u)^{-1}\dd u=0.
\end{equation}
If either endpoint is zero this follows from (ii). Otherwise use
Lemma~\ref{lem:descent} in the middle space with endpoints $a,b$.
For $s\ge3$ these are adapted to the first and last blocks of
\eqref{eq:merge}. For $s=2$ the integral is the value of the inner
function at the identity, and we use the zero-arrow case. In both
cases the smaller rank is at least two for such a pair, and the
induction hypothesis requires identities precisely through
\[
                 (k-2)-(s-2)-2=k-s-2\le k-4 .
\]
All the required identities descend. This proves \eqref{eq:short}.

\medskip
\noindent\textit{Recovering the original coefficient.}
Put
\[
                   E=R\rtimes N',\qquad D=R_0\rtimes N'.
\]
The group $N'$ acts trivially on $R/R_0$ since it fixes $B$
pointwise and induces the identity on the projection to $C$.
Thus $D$ is normal in $E$ and $E/D\simeq R/R_0$ is additive.
Every extension in \eqref{eq:extensions} is $N'$-invariant and
hence, multiplied by $\chi'$ on the second factor, gives a character
of $E$ extending $\chi|_D$. Varying $a_0,b_s$ gives every frequency
of $[E/D]$. The rational points of $E$ fix both endpoints.
Consequently \eqref{eq:short} gives all the premises of
Lemma~\ref{lem:inversion}, and
\begin{equation}\label{eq:D}
                          \av_{D,\chi|_D} f=0 .
\end{equation}

We finish by describing $N/D$. If $s\ge3$, $D$ is the kernel in
$N$ of the two adjacent projections
\[
 n\longmapsto
 \bigl(\operatorname{pr}_B n_{0,1},\, n_{s-1,s}|_C\bigr)
 \ \in\ \Hom(A_1,B)\oplus\Hom(C,A_{s-1}).
\]
Indeed, after removing the outer row and column, these are exactly
the entries lost on merging the two pairs in \eqref{eq:merge}.
If $s=2$, deleting the outer row and column defines a surjection
from $N$ onto the full upper radical on $B,A_1,C$ with kernel
$R_0=D$. In particular the quotient is
\[
  \left\{
  \begin{pmatrix}
   I_B & u & w\\
   0   & I_{A_1} & v'\\
   0   & 0     & I_C
  \end{pmatrix}
  \right\},\qquad w\in\Hom(C,B),
\]
with zero-dimensional summands omitted. The block $w$ is essential
when $B$ and $C$ are both nonzero. In either case $D$ is normal in
$N$. Integrate \eqref{eq:D} at translates over $[N/D]$ with the
factor from $\chi$. This proves \eqref{eq:flag}. Only $[E/D]$
was used for Fourier inversion.
\end{proof}

\section{Recovering a function by varying the flag}\label{sec:inversion}

Fix a rational two-plane $A_0\subset F^n$. For a decomposition
with $j$ arrows let $K_j$ denote the subgroup of its upper radical
with all adjacent blocks zero. Thus $K_j$ consists of the entries
of block gap at least two. It depends on the decomposition, and
$K_1$ is trivial.

\begin{lemma}[Removing blocks]\label{lem:remove}
Let $s\ge1$ and $n-2s\ge 2$. Let $Z_0$ be a continuous function on
$G_n(\A)$ invariant on the left under the rational pointwise
stabilizer of $A_0$. Suppose that for every rational decomposition
starting with $A_0$ of dimensions
\begin{equation}\label{eq:dims}
              \underbrace{2,\ldots,2}_{s\text{ blocks}},\ n-2s
\end{equation}
and every choice of the maps in \eqref{eq:flagchar}, the corresponding
coefficient of $Z_0$ vanishes. Then $Z_0=0$.
\end{lemma}
\begin{proof}
Each radical fixes $A_0$ pointwise. Its quotient by $K_s$ is the
vector group of adjacent entries. By Lemma~\ref{lem:inversion}
the $K_s$-average vanishes at every translate for every decomposition
\eqref{eq:dims}.

Suppose that the same assertion has been proved with $j$ in place
of $s$, where $2\le j\le s$. Take a decomposition with $j-1$
arrows and write it as
\[
                A_0,\ldots,A_{j-2},B,\qquad
       \dim A_i=2,\quad \dim B=n-2(j-1).
\]
Let $X=\Hom(B,A_{j-2})$ be the corresponding adjacent root block,
embedded by $x\mapsto I+x$. At fixed $g$ consider
\[
         \Phi(x)=\int_{[K_{j-1}]} Z_0(u(I+x)g)\dd u .
\]
The group $X$ normalizes $K_{j-1}$ since the latter is the kernel
of the adjacent projection. Rational elements of $X$ fix $A_0$
pointwise. Hence $\Phi$ is periodic modulo $X(F)$.

A Fourier frequency on $[X]$ is given by a map $T:A_{j-2}\to B$.
Choose a two-plane $P_1\subset B$ containing $\im T$, even when
$T$ has rank zero or one, and choose a complement $Q_1$ in $B$.
Refine the decomposition by splitting $B=P_1\oplus Q_1$ in that
order. In the new decomposition
\begin{equation}\label{eq:kernel}
 K_j=K_{j-1}\rtimes X_0,\qquad X_0=\Hom(Q_1,A_{j-2}),
\end{equation}
where maps in $X_0$ vanish on $P_1$. In fact the old entries into
$A_i$ for $i\le j-3$ from $B$ split into both new blocks, and
the sole new gap of at least two is from $Q_1$ to $A_{j-2}$.
This also proves \eqref{eq:kernel} when $j=2$.

The character $\psi(\tr(Tx))$ is trivial on $X_0$ since $xT=0$
there. In the Fourier coefficient at $T$, integrate along $[X_0]$
first. Together with the integral defining $\Phi$ this is the
$K_j$-average at a translate, which vanishes by hypothesis.
The refinement was allowed to depend on $T$. All Fourier
coefficients of $\Phi$ are therefore zero. Evaluation at $x=0$
gives the $K_{j-1}$ assertion. Descending to $j=1$ proves the lemma.
\end{proof}

\section{Lines, hyperplanes and cuspidal automorphy}\label{sec:finish}

For any rational line $L$ and hyperplane $H$ let
\[
        V_L(g)=V(\delta_Lg),\qquad U_H(g)=U(\delta_Hg),
\]
where $\delta_L,\delta_H\in G_n(F)$ carry $L$ to $L_0$ and $H$
to $H_0$, respectively. The stabilizer invariances make the
definitions independent of the choices. When $L\subset H$ we can
take a single matrix for both choices. Accordingly, for any
decomposition $A_\bullet$, any $0\ne e\in A_0$ and any nonzero
covector $h$ supported on $A_s$, Theorem~\ref{thm:flag} gives
\begin{equation}\label{eq:compare}
 hT_{s-1}\cdots T_0e=0
 \quad\Longrightarrow\quad
 \av_{N(A_\bullet),\chi_T}U_{\ker h}
      =\av_{N(A_\bullet),\chi_T}V_{Fe}
\end{equation}
whenever the identities through $n-s-2$ are available. Indeed choose
the common rational matrix to carry $e$ to $e_1$ and to have last
row $h$. Conjugate the integration group by that matrix. The trace
pairings in \eqref{eq:flagchar} and the scalar on the left of
\eqref{eq:compare} are unchanged in the transported coordinates.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to treat $n\ge5$. Put
\[
            r=\lfloor n/2\rfloor,\qquad s=n-r-2.
\]
Then $s\ge1$ and $n-s-2=r$, so Proposition~\ref{prop:projection}
and Lemma~\ref{lem:basic} supply \eqref{eq:compare}.

Fix two distinct rational lines $L,L'$ and let $A_0=L+L'$.
For any decomposition \eqref{eq:dims} and any character $\chi_T$,
choose $h\in A_s^*$ nonzero annihilating $\im T_{s-1}$, and
extend it by zero. Such a choice exists since $\dim A_s$ is
three or four whereas $\dim A_{s-1}=2$. The same hyperplane
$H=\ker h$ works in \eqref{eq:compare} for both lines. Subtracting
the two equalities gives
\[
              \av_{N(A_\bullet),\chi_T}(V_L-V_{L'})=0 .
\]
The difference is invariant under the rational pointwise stabilizer
of $A_0$. Lemma~\ref{lem:remove} shows $V_L=V_{L'}$. Thus $V_L$
is independent of the line, and $V$ is left $G_n(F)$-invariant:
for $\gamma\in G_n(F)$, $V(\gamma g)=V_{\gamma^{-1}L_0}(g)$.

To see the corresponding assertion for $U$, apply the same line
argument to $U'=V\circ\iota_n$ and $V'=U\circ\iota_n$.
We detail why \eqref{eq:compare} holds for this pair. The map
$\iota_n$ implements the action on the dual space with its basis
reversed. Thus it exchanges line and hyperplane stabilizers by
taking annihilators. It maps an upper radical to the upper radical
on the reversed dual blocks $A_s^*,\ldots,A_0^*$, using $w_n$
to identify the dual with the coordinate space. Inversion negates
each adjacent entry, so the transported arrows are
$-T_{s-1}^*,\ldots,-T_0^*$, in this order. With initial vector
$h$ and terminal covector $e$ in the double dual, the scalar becomes
\[
    e\,(-T_0^*)\cdots(-T_{s-1}^*)h
                =(-1)^s hT_{s-1}\cdots T_0e .
\]
The zero condition is preserved. The comparison for the dual pair
is consequently \eqref{eq:compare} in the reversed dual blocks
with its two sides interchanged. Theorem~\ref{thm:flag} allowed
arbitrary block dimensions, so this comparison is available before
imposing \eqref{eq:dims}. We obtain the rational invariance of
$V'=U\circ\iota_n$ and hence of $U$.

We now have $U_H=U$ and $V_L=V$ for all $H,L$. For each of the
flags \eqref{eq:dims} and every character use the same choice of $h$
annihilating the last image. Equation~\eqref{eq:compare} kills the
coefficient of $U-V$ itself. A final application of
Lemma~\ref{lem:remove} yields $U_\xi=V_\xi$ for every $\xi$.

By the Whittaker converse criterion \cite[pp.~5--6]{JL}, this
realizes $\pi$ automorphically. More explicitly, the map
$\xi\mapsto U_\xi$ intertwines right translations and is nonzero
by Whittaker extraction. Rational invariance and the vanishing of
the standard maximal constant terms give the cuspidal embedding
as in \cite[\S6, p.~189]{CPS94}. Indeed every rational parabolic
is rationally conjugate to a standard one, and its constant term
can then be computed by first integrating over the radical of a
containing standard maximal parabolic.
\end{proof}

\begin{example}[Rank nine]
Here $r=4$, $s=3$ and the dimensions are $(2,2,2,3)$.
After choosing $h$ to kill the image of $T_2$, remove the two
endpoints. The middle rank is seven and the merged blocks have
dimensions $(3,4)$. The single inner arrow is $T_1$ extended by
zero on the extra initial coordinate and included into the enlarged
last block. Its pairing on every extension is $hT_2T_1T_0 e=0$.
The central average in rank seven uses identities through rank
four. The two refinements in Lemma~\ref{lem:remove} recover the
function from the averages for three arrows.
\end{example}

\end{document}